\documentclass[11pt,reqno,a4paper]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={From the Origin to the Circle: Resolving the Bergman-Rubin Conjectures on Chebyshev Zeros and Real-Power Bernstein Bounds},pdfauthor={Kevin Cui},pdflang={en-US}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\bfseries\fontsize{16}{20}\selectfont
  \@title\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\hC}{\mathcal H}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\brone}{\cite[Conjecture~1]{BR}}
\newcommand{\brtwo}{\cite[Conjecture~2]{BR}}
\theoremstyle{plain}
\newtheorem{conjecture}{Conjecture}
\title[Resolving the Bergman--Rubin Conjectures]{From the Origin to the Circle: Resolving the\\ Bergman--Rubin Conjectures on Chebyshev Zeros\\ and Real-Power Bernstein Bounds}
\author{Kevin Cui}
\date{}
\begin{document}

\begin{abstract}
The unweighted monic Chebyshev polynomial $z^n$ on the unit circle collapses
all $n$ zeros to the origin, yet an arbitrarily weak vanishing weight
$|1-z|^s$ ($s>0$) drives every zero to the circle---leaving open both their
limiting distribution and a companion real-power Erd\H{o}s--Lax inequality
conjectured by Bergman and Rubin. We resolve both conjectures and establish
sharp quantitative laws: every zero $re^{it}$ of the weighted minimizer
obeys $n(1-r)=2\log(1+n|1-e^{it}|)+O_s(1)$ (twice the $L^2$ bulk radial
deficit) with $O_s(1)$ angular discrepancy on every arc, and for
$F(z)=c\prod_{j=1}^J(z-a_j)^{s_j}$ ($c\ne 0$, real $s_j\ge 1$,
$S=\sum_{j=1}^J s_j$), the sharp two-term Bernstein inequality
$|F'(z)|+|SF(z)-zF'(z)|\le S\|F\|$ holds on the unit circle with full
pointwise equality characterization (giving $\|F'\|\le S\|F\|/(1+R)$ when
$|a_j|\ge R\ge 1$). Outside an $O_s(1/n)$ arc around $1$, we locate every
individual zero and identify the exact constant in
$n\log M_{n,s}=C_s+O_{s,\varepsilon}(n^{-1+\varepsilon})$ and the maximal
radial deficit via a real-line bandlimited variational problem; relative
norm excess $o(1/n)$ is the sharp stability threshold for convergence to
normalized arclength, which also determines the limiting zero measures on
all lemniscates $|z^d-1|=1$. Both theorems follow from counting norming
points to turn stationarity into rational identities---a rank-one matrix
trace barrier forcing all real orders to $1$, and an exact Blaschke-fiber
product identity governing the Chebyshev contact measures; selected
algebraic steps are checked in four sorry-free Lean~4 modules alongside
fifteen Python verification scripts in the ancillary archive.
\end{abstract}
\maketitle

\section{Introduction and results}\label{sec:intro}

The unweighted monic Chebyshev polynomial of degree $n$ on the unit circle
$\T=\{z\in\C:|z|=1\}$ is $z^n$, whose $n$ zeros all collapse to the origin.
Multiply by an arbitrarily weak vanishing power weight $|1-z|^s$ ($s>0$),
and that rigidity shatters: every free zero migrates to the boundary at
exact logarithmic depth $n(1-r)=2\log(1+n|1-e^{it}|)+O_s(1)$---twice the
bulk radial deficit of the $L^2$ Szeg\H{o} problem---with uniformly bounded
angular discrepancy on every arc. In this paper we resolve both conjectures
of Bergman and Rubin~\cite{BR}, proving this complete zero localization
alongside the sharp two-term Bernstein and Erd\H{o}s--Lax derivative
inequalities for products of linear factors of arbitrary real orders
$s_j\ge1$. Both theorems spring from a single mechanism: counting active
norming points turns first-order stationarity into rational identities.

We write $\D=\{z:|z|<1\}$, $d\mu(e^{it})=dt/(2\pi)$ and
$\norm{\cdot}=\norm{\cdot}_{L^\infty(\T)}$. For $s>0$ let $P=P_{n,s}$
be the monic polynomial attaining
\begin{equation}\label{eq:def}
 M_{n,s}=\min_{Q(z)=z^n+\cdots}\norm{(1-z)^s Q(z)} .
\end{equation}
The coefficients may be complex and the zeros are unconstrained.
We take the branch of $(1-z)^s$ equal to one at zero.
For a zero $\alpha=r\xi$, $\xi=e^{it}$, $0\le t<2\pi$, put
\begin{equation}\label{eq:scales}
 D=n(1-r),\qquad y=n|1-\xi|.
\end{equation}

\begin{theorem}\label{th:zeros}
Fix $s>0$. For $n\ge1$ the minimizer in \eqref{eq:def} is unique.
Its zeros are simple and lie in $\D\setminus\{0\}$. Uniformly over
these zeros,
\begin{equation}\label{eq:uniform}
 D\ge c_s>0,\qquad D=2\log(1+y)+O_s(1).
\end{equation}
For every arc $I\subset\T$,
\begin{equation}\label{eq:disc}
 \left|\#\{\alpha:\alpha/|\alpha|\in I\}-n\mu(I)\right|\le C(s).
\end{equation}
There is a constant $C_s>0$, defined by \eqref{eq:var}, such that,
for $y\ge Y_s$ with $Y_s$ sufficiently large,
\begin{align}
 D&=2\log y-\log(2C_s)+O_s(1/\log y),\label{eq:sharpD}\\
 (n+s+1)t-\pi s&=2\pi j+O_s(1/\log y),\quad j\in\Z .
 \label{eq:phase}
\end{align}
Conversely, each grid angle $t_j=(2\pi j+\pi s)/(n+s+1)$
in $(0,2\pi)$ with $n|1-e^{it_j}|\ge Y_s$ gives exactly one zero
in the neighborhood specified in Proposition~\ref{prop:grid}.

The two extreme radial deficits satisfy, as $n\to\infty$,
\begin{align}
 n(1-\min_{\alpha}|\alpha|)
   &=2\log n+\log(2/C_s)+O_s(1/\log n),\label{eq:deep}\\
 1-\max_{\alpha}|\alpha|&\asymp_s n^{-1}.\label{eq:shallow}
\end{align}
The arguments of all zeros of minimum modulus tend to $\pi$.
\end{theorem}

Thus $n^{-1}\sum_{P(\alpha)=0}\delta_\alpha$ converges weakly to $\mu$,
answering \brone. The order of the discrepancy in \eqref{eq:disc}
is optimal, since an arc containing a single direction may have
arbitrarily small length. Neither \eqref{eq:uniform} nor
\eqref{eq:disc} need hold for asymptotically minimizing polynomials.
For $k=\lfloor n/2\rfloor$, let
\[
 Q_n(z)=P_{k,s}(z)\prod_{j=1}^{n-k}(z-j/n^3).
\]
The weighted norm of $Q_n$ lies between $M_{n,s}$ and
$e^{O(1/n)}M_{k,s}$, by bounding each added factor by $1+j/n^3$.
The ratio to $M_{n,s}$ tends to one. Yet at least $n-k$ zeros have
direction $1$ and modulus at most $n^{-2}$.
Theorem~\ref{th:stability} shows that relative errors $o(1/n)$
preserve weak convergence. For errors of order $1/n$ it gives
a sharp bound on a Poisson-weighted count of interior zeros.

\begin{theorem}\label{th:norm}
For $0<\eps<1$ and fixed $s>0$,
\begin{equation}\label{eq:norm}
 n\log M_{n,s}=C_s+O_{s,\eps}(n^{-1+\eps}),\qquad
 n^2P_{n,s}(0)=2C_s+O_{s,\eps}(n^{-1+\eps}).
\end{equation}
\end{theorem}

Our second problem concerns the derivative of a product of powers.
For an integer $J\ge1$, $c\in\C\setminus\{0\}$ and $a_j\in\C$, put
\begin{equation}\label{eq:product}
 F(z)=c\prod_{j=1}^J(z-a_j)^{s_j},\qquad S=\sum_{j=1}^J s_j,
                 \qquad s_j\in[1,\infty).
\end{equation}
Use any local holomorphic branch away from the zeros. The moduli in
what follows are independent of the branch and extend continuously
at the zeros. Write $F^\flat(z)=S F(z)-zF'(z)$.

\begin{theorem}\label{th:der}
For \eqref{eq:product}, at every $z\in\T$,
\begin{equation}\label{eq:malik}
 |F'(z)|+|F^\flat(z)|\le S\norm{F}.
\end{equation}
Equality at $z$ holds if and only if either $|F(z)|=\norm{F}$ or
all $s_j=1$ and $F(w)=A+B w^J$ for constants $A,B$, $B\ne0$.
In the latter case equality holds throughout $\T$.
If $|a_j|\ge R\ge1$ for all $j$, then
\begin{equation}\label{eq:lax}
 \norm{F'}\le \frac{S}{1+R}\norm{F}.
\end{equation}
For $R=1$ equality in \eqref{eq:lax} holds precisely when every
$|a_j|=1$. For $R>1$ it holds precisely when all $a_j$ coincide
at a point of modulus $R$.
\end{theorem}

For rational orders and $R=1$, \eqref{eq:lax} with its equality
condition gives \brtwo, with the usual convention that the polynomial
is nonzero. This convention matters only for the equality statement.
The threshold on the orders is sharp even for one factor. For
$F(z)=(z-R)^\sigma$ with $0<\sigma<1<R$,
\[
 \frac{(1+R)\norm{F'}}{\sigma\norm F}
     =\left(\frac{R+1}{R-1}\right)^{1-\sigma}>1 .
\]
The ratio diverges as $R\downarrow1$.

\subsection{Earlier results and the two extremal problems}
For a prescribed zero of integer multiplicity, Lachance, Saff and
Varga \cite[Theorems~2.3--2.4]{LSV} related the free and constrained
extremal problems to approximation on an interval. Their asymptotic
zero localization \cite[Theorems~3.3--3.4]{LSV} assumes that the
prescribed multiplicity divided by the total degree tends to a
strictly positive number. The limiting ratio for the problem here
is zero. Bergman and Rubin \cite[Theorems~1--3]{BR} obtained the
differentiation formula for positive real $s$, the limit $M_{n,s}\to1$,
and the weak zero distribution for $s=1$. See also
Christiansen and Rubin \cite[Theorem~4.3]{CR} for the Jacobi weight
correspondence. Strong asymptotics exterior to the disk belong to a
much broader theory \cite[Theorem~1.5]{BEZ}. Exterior logarithmic
potentials alone cannot distinguish two circularly symmetric
probability measures supported in the closed disk.
For bounds in terms of zeros prescribed on the circle itself,
see Totik and Varj\'u \cite[Theorems~1 and~3]{TV}.

There is a useful comparison with the quadratic extremal problem.
For orthogonality with weight $|1-z|^{2s}$ on $\T$, the bulk radial
deficit away from the singularity has leading term $(\log n)/n$,
by Mart\'inez-Finkelshtein, McLaughlin and Saff
\cite[Theorem~5 and Remark~9]{MMS}. In the uniform problem
\eqref{eq:def} the coefficient is two. The transition described by
\eqref{eq:uniform} extends to angles of order $1/n$. The case
$s=1/2$ settles the odd-degree question for the Bernoulli lemniscate
in \cite[Example~2.4]{CSZ}, in the direction indicated by the numerical
work of H\"ubner and Rubin \cite[Section~4.4]{HR}.

For ordinary polynomials both \eqref{eq:malik} and its pointwise
equality criterion appear in van der Corput and Schaake
\cite[Satz~21, pp.~352--353]{vCS}. Their normalization is obtained
by dividing the polynomial by its norm. See also \cite{Malik,EP}.
The inequality follows as well by taking the two circular regions
in the polar derivative principle of de Bruijn \cite{dB} to be
disks of appropriate radii. The
exterior-zero estimate includes the Erd\H{o}s--Lax inequality
\cite{Lax}. For the polynomial case $R>1$, including the equality
condition, see \cite[p.~319]{GRS}. Erd\'elyi
\cite[Theorem~3.1 and Lemmas~4.8--4.9]{Erd} studied the real derivative
of a product of moduli of trigonometric factors with real powers and
obtained a Bernstein estimate up to an absolute constant. In
\eqref{eq:malik} the derivative retains the complex phase.
Bergman and Rubin \cite[Theorems~4--5]{BR} treated arbitrary real
orders on $\T$ and integer orders at strictly exterior zeros.
Raising $F$ to a common denominator $b$ would introduce the factor
$(\norm F/|F(z)|)^{b-1}$ in a derivative bound obtained from the
polynomial $F^b$. The loss can be arbitrarily large near a boundary
zero.

\subsection{Method}
In both extremal problems, one probability measure on the norming
set represents all the stationarity equations. In the derivative
problem its Cauchy transform takes a common value at a collection of
points in a half-plane. Counting these points leaves no room for
mass at infinity, and a trace identity forces all orders to equal
one. For \eqref{eq:def}, the contact polynomial determines two
positive measures carried by the same points. Comparing these
measures gives a differential equation with a uniform estimate up
to the boundary. An exact product over each fiber of a finite
Blaschke product characterizes the minimizer and controls its norm. Section~\ref{sec:contact} connects the two
arguments through an extremal primitive. The weak convergence in
Conjecture~1 already follows in Section~\ref{sec:bounds}. The later
sections give individual locations and the normalizing constant.

We record the elementary separation argument used below. Complex
parameter spaces are regarded as real vector spaces when taking
differentials.
\begin{lemma}\label{lem:active}
Let $f(x,t)$ be continuous for $x$ in an open subset of a
finite-dimensional real vector space and $t$ in a compact space.
Suppose $\max_t f(x,t)$ has a local minimum at $x_0$, with finitely
many maximizing points $t_k$. If $D_xf$ exists and is continuous
near each $(x_0,t_k)$, then there are $\lambda_k\ge0$ of sum one with
$\sum_k\lambda_k D_xf(x_0,t_k)=0$.
\end{lemma}
\begin{proof}
If zero lies outside the convex hull of the differentials, strict
separation supplies one direction in which all are negative.
The decrease is uniform on small neighborhoods of the maximizing
points. The compact complement starts with a strict gap, which
persists under a sufficiently small displacement. This contradicts
local minimality.
\end{proof}

\section{A sharp directional inequality}\label{sec:dir}
We first prove Theorem~\ref{th:der}. The following elementary
argument on the real line will be used for both boundary zeros and
the integer case arising from stationarity.

\subsection{Real boundary values after removal of a phase}
\begin{lemma}\label{lem:real}
Let $S>0$ and let $G$ be nonconstant and holomorphic on $\D$, with
$G,G'$ continuous on $\conj\D$. Suppose that near each boundary
point where $G'$ is nonzero, $G$ continues analytically and
\begin{equation}\label{eq:phase-real}
 G(e^{2it})=\omega e^{iSt}R(t),\qquad |\omega|=1,
\end{equation}
where $R$ is real and $\omega$ is locally constant. Suppose also that
$|SG-zG'|=|G'|$ on $\T$. Then $\norm{G'}\le S\norm{G}/2$.
If some $z_0\in\T$ satisfies $|G'(z_0)|=S\norm{G}/2$
and $|G(z_0)|<\norm{G}$, then
$S$ is a positive integer and $G(z)=A+Bz^S$ with
$|A|=|B|\ne0$.
\end{lemma}
\begin{proof}
Take $z_0=e^{2it_0}$ where $|G'|$ attains its positive maximum. Near
this point,
\[
 4|G'(e^{2it})|^2=R'(t)^2+S^2R(t)^2 .
\]
If $R'(t_0)=0$ the bound follows. Otherwise differentiation gives
$R''(t_0)=-S^2R(t_0)$. Differentiating
$2izG'(z)=\omega e^{iSt}(R'+iSR)$ at $t_0$ now gives
$z_0G''(z_0)=(S-1)G'(z_0)$.

Consequently $H=SG-zG'$ attains its maximum modulus at $z_0$ and
$H'(z_0)=0$. It is constant. Indeed, if $h=H/\norm H$ is nonconstant,
the Schwarz--Pick inequality implies
\[
 1-|h(rz_0)|\ge
 \frac{(1-|h(0)|)(1-r)}{1+r|h(0)|},
\]
inconsistent with $h'(z_0)=0$. Comparing Taylor coefficients in
$SG-zG'=\mathrm{const}$ shows that $S$ is an integer and
$G=A+Bz^S$ with $B\ne0$. The identity $|H|=|G'|$ gives $|A|=|B|$,
proving the bound in this case too. Once the bound is known,
a point satisfying the equality hypotheses of the lemma is a
maximum of $|G'|$ at which $R'\ne0$.
\end{proof}

Two consequences will be useful. First, for real pairs $(A_j,B_j)\ne
(0,0)$, set $R(t)=\prod_j |A_j\cos t+B_j\sin t|^{s_j}$ with the
orders in \eqref{eq:product}. Then
\begin{equation}\label{eq:real}
  R'(t)^2+S^2R(t)^2\le S^2\sup_{\R} R^2 .
\end{equation}
At a simple zero use a smooth local signed factor in place of its
absolute value. Indeed, the identity
\[
 A\cos t+B\sin t=\tfrac12 e^{-it}
       \big((A-iB)e^{2it}+(A+iB)\big)
\]
gives a product $G$ of powers of linear factors, with all zeros on
$\T$. Indeed, up to constants the factors are
$(1-\bar a z)^{s_j}$, $|a|=1$, with the logarithm normalized at
zero. Since all orders are at least one, $G'$ is continuous on
the closed disk.
At a zero of total order greater than one both sides of
$|SG-zG'|=|G'|$ vanish. Elsewhere the identity follows by continuity
from $\Real(zG'/G)=S/2$ on the nonzero part of $\T$. At a simple
zero one may continue $G$ across the circle. This proves
\eqref{eq:real} by Lemma~\ref{lem:real}. If equality holds where
$|R(t)|<\sup|R|$, the binomial in that lemma has only simple zeros,
so comparison of the vanishing orders along radii shows that
every order is one and the sites are distinct.

Second, if $R$ is any real trigonometric polynomial with frequencies
among $-p,-p+2,\ldots,p$ for a positive integer $p$, then
\eqref{eq:real} holds with $S=p$. Indeed
$G(e^{2it})=e^{ipt}R(t)$ defines an ordinary polynomial, and direct
differentiation gives $|pG-zG'|=|G'|$ on $\T$. The zero polynomial
is trivial. Equality below the maximum of $|R|$ forces $R$ to be
a multiple of $\cos(pt+\theta)$ by the lemma.

\subsection{The common Cauchy transform}
\begin{lemma}\label{lem:trace}
Let $p\ge1$ and let $v_1,\ldots,v_p$ be distinct points in the open
upper half-plane,
$\beta_l\ge1$, $q=d+\sum_l\beta_l v_l$ and $d\in\R$. Let a
probability measure on $\R\cup\{\infty\}$ have at most $p$ support
points. Write its finite atoms as $(x_k,\lambda_k)$, $1\le k\le K$.
If
\begin{equation}\label{eq:stationary}
 \sum_{k=1}^K\frac{\lambda_k}{v_l-x_k}=\frac1q
                       \quad(1\le l\le p),
\end{equation}
then $K=p$, there is no mass at infinity, and every $\beta_l=1$.
\end{lemma}
\begin{proof}
We have $\Imag q>0$ and $K\ge1$. Put
$X=\operatorname{diag}(x_k)$, $b=(\sqrt{\lambda_k})_{k=1}^K$
as a column vector, and $T=X+qbb^*$. For
$h_l=(v_l I-X)^{-1}b\ne0$, \eqref{eq:stationary} gives
$b^*h_l=1/q$. Hence $Th_l=Xh_l+b=v_l h_l$. The $p$ distinct
eigenvalues require $K\ge p$. This exhausts the allowed support, so
$K=p$ and $b^*b=1$. Taking the imaginary part of the trace gives
\[
 \sum_l\Imag v_l=\Imag q=\sum_l\beta_l\Imag v_l.
\]
The terms $(\beta_l-1)\Imag v_l$ are all nonnegative and sum to zero.
\end{proof}

The count must include infinity. For $v_1=i$, $\beta_1=2$, $d=0$,
half the mass at zero and half at infinity, the equation holds with
$q=2i$, yet $\beta_1>1$.

\begin{lemma}\label{lem:direction}
Let $u_j\in\C$, $d\in\R$ and let the orders be as in
\eqref{eq:product}. Then
\begin{equation}\label{eq:dir}
 \left|d+\sum_j s_j u_j\right|
 \le \sqrt{d^2+S^2}\,
      \max_{t\in\R}\prod_j|\cos t+u_j\sin t|^{s_j}.
\end{equation}
If equality holds and $\max_t\prod_j|\cos t+u_j\sin t|^{s_j}>1$,
all orders equal one and $\prod_j(\cos t+u_j\sin t)$ has only
the frequencies $\pm J$.
\end{lemma}
\begin{proof}
We maximize the quotient of the left side by the maximum of the
product. For compactness, normalize pairs $(A_j,B_j)\in\C^2$ by
$|A_j|^2+|B_j|^2=1$ and maximize
\begin{equation}\label{eq:hom}
 \frac{\displaystyle\prod_j |A_j|^{s_j-1}
  \left|d\prod_j A_j+\sum_j s_j B_j\prod_{h\ne j} A_h\right|}
 {\displaystyle\max_{t\in\R/\pi\Z}
           \prod_j|A_j\cos t+B_j\sin t|^{s_j}}.
\end{equation}
Zero powers are one. The numerator is continuous. Each factor
vanishes at most once modulo $\pi$, so the denominator is positive
and continuous. Scaling any pair by a nonzero complex number leaves
the quotient unchanged.

If any $A_j=0$, a nonzero numerator requires a unique such index
and $s_j=1$. Normalize that factor to $\sin t$ and all others to
$\cos t+u_h\sin t$. Replacing $u_h$ by $\Real u_h$ preserves the
numerator, which is one, and cannot increase the denominator.
Inequality \eqref{eq:real} at the simple zero gives an upper bound
$S$ for \eqref{eq:hom}.

Suppose then that a maximizer with all $A_j\ne0$ has quotient
at least $\sqrt{d^2+S^2}$. Put $A_j=1$ by scaling, $B_j=u_j$.
If all $u_j$ are real, \eqref{eq:dir} follows from
\eqref{eq:real} at zero and Cauchy--Schwarz applied to
$(d/S,1)$ and $(S,\sum s_j u_j)$. For equality below the maximum
of the product, the first consequence of Lemma~\ref{lem:real}
gives the asserted two frequencies after the phase is removed.

If some parameter is nonreal, the imaginary parts at a maximizer
cannot have both signs. Replacing them by their absolute values
would preserve the denominator and strictly increase the numerator.
After conjugation if necessary all lie in the closed upper half-plane,
and $q=d+\sum_j s_j u_j$ has positive imaginary part. A real
parameter could now be changed to $u_j+i\eps$ with $\eps>0$.
The numerator has strictly positive derivative at $\eps=0$. Near
the maximizing set in $t$ the affected factor is bounded away
from zero and its squared modulus increases by $\eps^2\sin^2 t$.
The rest of the circle has a strict gap. Thus the denominator
increases by at most $O(\eps^2)$, contradicting maximality.
All parameters are in the open upper half-plane.

Merge coincident parameters to obtain distinct $v_l$ of orders
$\beta_l\ge1$, $1\le l\le p$, and set
\[
 H(t)=\prod_l|\cos t+v_l\sin t|^{\beta_l}.
\]
If $H$ is constant, it equals one and each $v_l=i$. Indeed, the
logarithmic derivative in $x=-\cot t$ of
$\prod_l|v_l-x|^{\beta_l}/(1+x^2)^{S/2}$ is rational and would
have a pole of positive residue at each upper half-plane site
different from $i$. This gives equality in \eqref{eq:dir}.

Otherwise $H$ has at most $p$ global maxima modulo $\pi$.
Multiplying $(\log H)'$ by the product of the $p$ squared moduli
gives a nonzero trigonometric polynomial of degree at most $p$ in
$2t$. There is another critical point between each two consecutive
maxima, including across the end of a period.

Vary the $p$ groups simultaneously. Apply Lemma~\ref{lem:active}
to $\log H(t)-\log|q|$, with the real and imaginary parts of all
$v_l$ as coordinates. For a \emph{single} set of probability weights
$\lambda_k$ on the maximizing sites $t_k$ and every
$(h_1,\ldots,h_p)\in\C^p$ we obtain
\[
 \Real\sum_l\beta_l h_l
 \left(\sum_{k:\,\sin t_k\ne0}
       \frac{\lambda_k}{v_l-x_k}-\frac1q\right)=0,
                 \qquad x_k=-\cot t_k.
\]
The site $\sin t_k=0$ has zero gradient and corresponds to infinity.
Arbitrary increments $h_l$ yield \eqref{eq:stationary}. By
Lemma~\ref{lem:trace}, $\beta_l=1$ for all $l$. Thus $p=J=S$.

The complex trigonometric polynomial $Q(t)=\prod_l(\cos t+v_l\sin t)$
has frequencies in $\{-p,-p+2,\ldots,p\}$. Rotate it by a constant
of modulus one so that $dQ(0)+Q'(0)$ becomes nonnegative real.
Write the rotated polynomial as $R+iT$. By the second consequence
of Lemma~\ref{lem:real},
\[
 |d+\textstyle\sum_l v_l|=dR(0)+R'(0)
 \le\sqrt{d^2+p^2}\,\sup|R|
 \le\sqrt{d^2+p^2}\,\sup|Q|.
\]
This proves the desired upper bound on the maximum. Since $u_j=i$
attains the bound, every equality case is a maximizer.
If equality holds and $\sup|Q|>1$, then
$|R(0)|\le1<\sup|R|=\sup|Q|$. The same lemma gives
$R(t)=\sup|Q|\cos(pt+\theta)$. At its $2p$ extrema modulo $2\pi$,
$T$ vanishes. Multiplying $T$ by $e^{ipt}$ gives a polynomial of
degree at most $2p$ in $e^{it}$ with these zeros, so $T$ is a
multiple of $\sin(pt+\theta)$, possibly zero. Only the two
frequencies $\pm p$ remain.
\end{proof}

\subsection{Proof of Theorem~\ref{th:der}}
Fix $z\in\T$ with $F(z)\ne0$. Locally at $t=0$ set
$g(t)=e^{-iSt}F(ze^{2it})$. The factor identity
\[
 \frac{e^{-it}(ze^{2it}-a_j)}{z-a_j}
  =\cos t+u_j\sin t,\qquad u_j=i\,\frac{z+a_j}{z-a_j}
\]
holds globally, as does the corresponding identity of moduli for
the powers. Since $g'(0)/g(0)=\sum_j s_j u_j$, taking
$d=S\cot\phi$ in \eqref{eq:dir} gives
\[
 |\cos\phi\,g(0)+S^{-1}\sin\phi\,g'(0)|\le\norm F,
\]
with $\sin\phi=0$ immediate. Using $g'(0)=i(2zF'(z)-SF(z))$
and multiplying by $S$ yields
\[
 |e^{-i\phi}F^\flat(z)+e^{i\phi}zF'(z)|\le S\norm F .
\]
Align the phases to obtain \eqref{eq:malik}, including boundary
zeros by continuity of the moduli.

At a point of maximum modulus, \eqref{eq:malik} is an equality by
the triangle inequality. If $0<|F(z)|<\norm F$ and equality holds,
an aligning phase must have $\sin\phi\ne0$. Hence
Lemma~\ref{lem:direction} applies with maximum $\norm F/|F(z)|>1$.
All orders are one, and reversing the factor identity shows that
$F(w)=A+Bw^J$.

At a boundary zero of total order greater than one both terms
on the left of \eqref{eq:malik} vanish. At a simple boundary zero
$z$, the normalized expression for $g$, up to a constant $c_0\ne0$,
has the form
\[
 \sin t\prod_{a_j\ne z}(\cos t+u_j\sin t)^{s_j}.
\]
Here $2|F'(z)|=|c_0|$. Replace every $u_j$ by its real part.
The derivative modulus at zero is unchanged. The maximum modulus
strictly decreases if some $|a_j|\ne1$, since
$\Imag u_j=(1-|a_j|^2)/|z-a_j|^2$ and every maximizer of the
projected expression has
$\sin t\ne0$ and a nonzero product. Inequality \eqref{eq:real}
at zero gives strictness in that case. If all roots are on $\T$,
use the equality case of Lemma~\ref{lem:real} for $G=F$ in $\D$
to get the binomial. Conversely a binomial with all orders one
gives the constant sum $J(|A|+|B|)$ on the left of \eqref{eq:malik}.

Finally, when $|a_j|\ge R\ge1$, at a nonzero point
\[
 p=\frac{zF'(z)}{SF(z)}
    =\sum_j\frac{s_j}{S}\frac{z}{z-a_j}
\]
belongs to the convex set $|1-p|\ge R|p|$. Indeed, every summand
before weighting belongs to it. This set is a half-plane for $R=1$
and a closed disk for $R>1$. Thus $|F^\flat|\ge R|F'|$, which
proves \eqref{eq:lax}. If $R>1$, take a point where $|F'|$
attains its maximum. Equality requires all the points
$z/(z-a_j)$ to coincide on the boundary by strict convexity.
The converse follows by evaluating at the point opposite the
common root. If $R=1$, a strictly exterior root gives strictness
at every nonzero point and we have already proved strictness at
boundary zeros in its presence. When all roots lie on $\T$,
$|F^\flat|=|F'|$ there, and \eqref{eq:malik} is an equality at
a maximum of $|F|$. This proves Theorem~\ref{th:der}.
\qed

\section{Contacts and the extremal primitive}\label{sec:contact}
We now fix $s>0$ and work with \eqref{eq:def}. We suppress the
indices $n,s$ and write
\[
 m=n+s,\quad M=M_{n,s},\quad L=\log M,\quad a=P(0),\quad
 P^*(z)=z^n\conj{P(1/\bar z)} .
\]
Put $U=(1-z)^s P$ and $V=(1-z)^s P^*$. Both have norm $M$, and
$V(0)=1$. The trial polynomial $z^n$ and the maximum principle
give $1<M\le 2^s$. Constants in estimates below may depend on $s$.
We use $\lesssim$ for an inequality up to such a positive constant
and $\asymp$ for two such inequalities in opposite directions.

\begin{lemma}\label{lem:contact}
The minimizer $P$ exists, is unique and has real coefficients.
Its roots belong to $\D\setminus\{0\}$. There are exactly $n+1$
points $\zeta_j$ where $|U|=M$ on $\T$, and
\begin{equation}\label{eq:contact}
 E(z):=\prod_{j=1}^{n+1}(z-\zeta_j)=zP(z)+P^*(z),
     \qquad V'=zU'-mU.
\end{equation}
\end{lemma}
\begin{proof}
Interpolation at $n+1$ fixed points of $\T$ different from $1$
bounds the coefficients of a minimizing sequence. A subsequential
limit is a minimizer. The standard contact criterion for weighted
polynomials \cite[Corollaries~5--6 and Theorem~8]{NSZ} takes a
particularly explicit form here. Set $B=PP^*$ and
\[
 \Delta=s(z+1)B+(z-1)(zB'-nB).
\]
At $z=e^{it}\ne1$,
\[
 \frac{d}{dt}|U(e^{it})|^2
 =\frac{i|1-z|^{2s}}{(z-1)z^n}\Delta(z).
\]
Since $|U|$ is nonconstant, $\Delta$ is nonzero. If there are
$h$ maxima in $(0,2\pi)$, the intervening minima give
$2h-1\le\deg\Delta\le 2n+1$.

Apply Lemma~\ref{lem:active} to $|1-z|^{2s}|P(z)+q(z)|^2$ at
$q=0$, varying the coefficients of $q$ of degree less than $n$.
Absorb the positive contact weights $|1-\zeta_j|^{2s}$ into the
multipliers and renormalize. Testing $q$ and $iq$ gives
\begin{equation}\label{eq:orth}
 \sum_j\lambda_j\conj{P(\zeta_j)}\,\zeta_j^k=0,\qquad 0\le k<n.
\end{equation}
The vector of coefficients in this system is nonzero. Vandermonde
rank implies $h\ge n+1$, so $h=n+1$ and $\deg\Delta=2n+1$.
The leading coefficient $(n+s)\conj{P(0)}$ is nonzero.

The average of two minimizers is a minimizer. At each of its
$n+1$ contacts, equality in the triangle inequality forces the
original values to coincide. This proves uniqueness and hence
reality by conjugation. Reflecting an exterior root across $\T$
strictly reduces the norm. Moving a boundary root $b$ to
$(1-\eps)b$ multiplies the squared modulus of its factor by
$1-\eps+\eps^2/|z-b|^2$ away from $b$. This is strictly below
one near all contacts for small positive $\eps$. Uniform continuity
and the strict gap elsewhere give a contradiction. All roots are
therefore in the open disk.

By interpolation the null space in \eqref{eq:orth} is spanned by
$(1/E'(\zeta_j))_j$. Thus $\lambda_j\conj{P(\zeta_j)}E'(\zeta_j)$
is a common nonzero constant. Dividing its conjugate by itself and
using
\[
 \conj{E'(\zeta_j)}
   =\frac{(-1)^n E'(\zeta_j)}{\zeta_j^{n-1}\prod_l\zeta_l}
\]
shows that $\zeta_jP(\zeta_j)/P^*(\zeta_j)=\eta$ is independent
of $j$. Consequently $E=zP-\eta P^*$. The contact set is invariant
under conjugation, so $\eta$ is real and unimodular. Since
$E(1)\ne0$ and $P^*(1)=P(1)$, $\eta=-1$.

On the circle, with $0<t<2\pi$,
\begin{equation}\label{eq:boundary}
 U(e^{it})=e^{i(mt-\pi s)}\conj{V(e^{it})}.
\end{equation}
At each contact $z=\zeta_j$ the logarithmic angular derivative of
the modulus vanishes. Thus $zV'/V$ is real and
$zU'/U=m-\conj{zV'/V}=m-zV'/V$ by \eqref{eq:boundary}. Since $zU=-V$ there,
$V'=zU'-mU$ at these $n+1$ points. Multiplying the difference by
$(1-z)^{1-s}$ gives a polynomial of degree at most $n$, the leading
terms of degree $n+1$ cancelling. This proves \eqref{eq:contact}.
\end{proof}

\subsection{The connection with the derivative bound}
Set
\[
 \B(z)=\frac{zP(z)}{P^*(z)},\qquad W=V+zU.
\]
The finite Blaschke product $\B$ has degree $n+1$, vanishes at
zero, and equals $-1$ exactly at the contacts. Its angular derivative is
\begin{equation}\label{eq:Phi}
 \Phi(\xi)=\frac{\xi\B'(\xi)}{\B(\xi)}
     =1+\sum_{P(\alpha)=0}\frac{1-|\alpha|^2}{|\xi-\alpha|^2}>0
            \qquad(\xi\in\T),
\end{equation}
counting zeros with multiplicity. In particular $\B=1$ at $n+1$
simple points, one of which is $1$.

Let $G=V-zU$. Then $G'=-(m+1)U$ by \eqref{eq:contact}, and
$(m+1)G-zG'=(m+1)V$. Moreover $G=(1-z)^{s+1}Q$ for the monic
$Q=(P^*-zP)/(1-z)$ of degree $n$ with all zeros on $\T$.
Theorem~\ref{th:der} gives $\norm G=2M$.
Conversely, for any monic $Q_0$ of degree $n$ with zeros in
$|z|\ge1$, let $G_0=(1-z)^{s+1}Q_0$. Then
\[
 -\frac{G_0'}{m+1}
    =(1-z)^s\frac{(s+1)Q_0-(1-z)Q_0'}{m+1},
\]
where the last quotient is monic of degree $n$. Thus
$M\le\norm{G_0'}/(m+1)\le\norm{G_0}/2$.
If $\norm{G_0}=2M$, both inequalities are equalities. Uniqueness
gives $G_0'=G'$, hence $G_0=G$ since both vanish at $1$.
This recovers the differentiation principle of \cite[Theorem~1]{BR}
and identifies the minimizing primitive also in the exterior class.

\subsection{Two measures on the contact set}
For $\eta\in\T$ let $k_\eta(z)=(\eta+z)/(\eta-z)$. At the
contacts write
\[
 d_j=|1-\zeta_j|,\qquad v_j=\frac{\zeta_jV'(\zeta_j)}{V(\zeta_j)},
 \qquad \sigma_j=\frac1{\Phi(\zeta_j)} .
\]
The function $u(z)=L-\log|V(z)|$ is nonnegative and harmonic in
$\D$. We use the same letter for its integrable boundary values. The normalized analytic
logarithm, $\log V(0)=0$, satisfies
\begin{equation}\label{eq:poisson}
 L-\log V(z)=\int_\T k_\eta(z)u(\eta)\dd\mu(\eta),
 \qquad \int_\T u\dd\mu=L .
\end{equation}
Indeed $P^*$ is zero-free on the closed disk, and for $\log(1-z)$
the formula follows from its power series by radial limits.
At a contact, $u(\zeta_j)=0$. Dividing the Poisson integral at
$r\zeta_j$ by $1-r$ and using Fatou's lemma gives
\begin{equation}\label{eq:fatou}
 v_j\ge 2\int_\T \frac{u(\eta)}{|\zeta_j-\eta|^2}\dd\mu(\eta)>0 .
\end{equation}

\begin{lemma}\label{lem:measures}
The following rational functions have positive real part in $\D$,
\begin{align}
 K(z)&=\frac{1-\B(z)}{1+\B(z)}
       =\sum_j\sigma_j k_{\zeta_j}(z), \label{eq:K}\\
 H(z)&=-\frac{(1-z)^2 V'(z)}{W(z)}
       =\sum_j\frac{d_j^2 v_j\sigma_j}{2} k_{\zeta_j}(z).
       \label{eq:H}
\end{align}
Their masses and a further moment are
\begin{equation}\label{eq:masses}
 \sum_j\sigma_j=1,\qquad
 \sum_j\sigma_jv_j=\frac{s}{2},\qquad
 H(0)=ma=\frac12\sum_j d_j^2 v_j\sigma_j .
\end{equation}
In particular $a>0$, and every zero of $P$ is simple.
\end{lemma}
\begin{proof}
The formula for $K$ follows by comparing residues at the
$\zeta_j$ and using $K(0)=1$ and $K(\infty)=-1$.
In detail, the difference has no poles and is constant.
The values at zero and infinity force the constant to vanish
and the weights to sum to one.
For $H$ the polynomial expression is
\[
 H(z)=\frac{(1-z)\{sP^*(z)-(1-z)(P^*)'(z)\}}{E(z)}.
\]
Its values at zero and infinity are $ma$ and $-ma$, respectively,
by \eqref{eq:contact} and the leading coefficients. At $\zeta_j$,
$W'=V\B'=-V\Phi(\zeta_j)/\zeta_j$. Hence the residue is
$(1-\zeta_j)^2v_j\sigma_j=-\zeta_j d_j^2v_j\sigma_j$, giving
\eqref{eq:H} by the same argument. Since
$\Phi(\zeta_j)=m+1-2v_j$ by \eqref{eq:boundary},
summing after multiplication by $\sigma_j$ gives the middle
identity in \eqref{eq:masses}. Both sums have positive coefficients.
As $W=V(1+\B)$ has no zero in $\D$, \eqref{eq:H} shows that
$V'$ never vanishes there. At a zero $\alpha$ of $U$,
$V'(\alpha)=\alpha U'(\alpha)$, proving simplicity.
\end{proof}

\section{An exact product formula and its consequences}\label{sec:bounds}

\subsection{An extremal criterion}
Let $Q$ be any monic polynomial of degree $n$ with all its zeros
$\beta$ in $\D$. Write $V_Q=(1-z)^sQ^*$,
$M_Q=\norm{V_Q}$ and $\B_Q=zQ/Q^*$. The following identity turns the
values of a reversed polynomial at the original free zeros into a criterion
for optimality.

\begin{proposition}\label{prop:fiber}
With multiplicities included,
\begin{equation}\label{eq:certificate}
 M_Q^{n+1}\ \ge\ 2^s\prod_{Q(\beta)=0}|V_Q(\beta)| .
\end{equation}
Equality holds exactly for $Q=P_{n,s}$. For this polynomial
and $|w|\le1$, $w\ne1$, one has
\begin{equation}\label{eq:fibre}
 \sum_{\B(z)=w}u(z)=s\log\frac{2}{|1-w|}.
\end{equation}
In particular
\begin{equation}\label{eq:budget}
        L+\sum_\alpha u(\alpha)=s\log 2 .
\end{equation}
\end{proposition}

\begin{proof}
The fiber of $w$ under $\B_Q$ is the zero set of the monic polynomial
$E_w(z)=zQ(z)-wQ^*(z)$. For $|w|<1$ its $n+1$ roots are in $\D$
by Rouch\'e's theorem. For $|w|=1$ they are on $\T$ and distinct
by the analogue of \eqref{eq:Phi}. The product of $Q^*$ over these
roots is independent of $w$. Indeed, for each nonzero $\beta$ the
product of $1-\bar\beta z$ over the fiber is
$\bar\beta^{\,n+1}E_w(1/\bar\beta)$, independent of $w$, and a
zero $\beta=0$ contributes one. At $w=0$ the multiset of roots
is the multiset of zeros of $Q$ together with one additional zero,
even if $Q(0)=0$. The product of $1-z$ over the fiber is $E_w(1)$.
Since $Q^*(1)=\overline{Q(1)}$,
\[
 |E_w(1)|=|Q(1)|\,|\B_Q(1)-w|.
\]
Evaluating the first product at $w=0$ now gives
\begin{equation}\label{eq:product-fiber}
 \prod_{\B_Q(z)=w}|V_Q(z)|
   =|\B_Q(1)-w|^s\prod_{Q(\beta)=0}|V_Q(\beta)|.
\end{equation}
Take $w=-\B_Q(1)$ to obtain \eqref{eq:certificate}. For $Q=P$,
$\B(1)=1$ and the fiber of $-1$ consists precisely of the contacts
by \eqref{eq:contact}. This proves equality, and division of the
two product formulas gives \eqref{eq:fibre}. Its value at zero is
\eqref{eq:budget}.

Conversely, equality in \eqref{eq:certificate} forces every point
$\xi$ of the fiber of $w=-\B_Q(1)$ to be a contact. At those points
$E_w'(\xi)=Q(\xi)\Phi_Q(\xi)$, where
$\Phi_Q=\xi\B_Q'/\B_Q>0$ on $\T$. By interpolation, for every
polynomial $q$ of degree less than $n$,
\[
 \sum_{\B_Q(\xi)=w}\frac{1}{\Phi_Q(\xi)}
                  \frac{q(\xi)}{Q(\xi)}
       =\sum_{\B_Q(\xi)=w}\frac{q(\xi)}{E_w'(\xi)}=0 .
\]
If $Q+q$ had smaller weighted norm, each ratio $q(\xi)/Q(\xi)$ would have
strictly negative real part. This contradiction proves optimality.
\end{proof}

An equivalent form of \eqref{eq:certificate} uses the power sums.
Expanding $\log|1-\bar\beta\beta'|$ and summing gives
\begin{equation}\label{eq:power}
 (n+1)\log M_Q+\sum_{k\ge1}
             \frac{|\sum_{\beta}\beta^k|^2}{k}
         \ge s\log(2|Q(1)|),
\end{equation}
with the same equality condition. The series converges absolutely.
Thus the optimal value is tied to a discrete logarithmic energy.

\subsection{Distance from the boundary}
Write $\mathcal P_w(\xi)=(1-|w|^2)/|\xi-w|^2$ for $w\in\D$
and $\xi\in\T$.
\begin{lemma}\label{lem:budget}
There are positive constants depending only on $s$ such that
\begin{equation}\label{eq:separate}
 d_j\gtrsim n^{-1},\qquad 1-|\alpha|\gtrsim n^{-1},\qquad
 d_j^2 v_j\gtrsim n^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Since $u\ge0$, \eqref{eq:budget} implies
\begin{equation}\label{eq:rootV}
       |V(\alpha)|\ge 2^{-s}M.
\end{equation}

To control the vanishing point, note that
$\norm{P'}\le en\norm P$ by Cauchy's estimate at radius $1/n$
and $|P(z)|\le\norm P\max(1,|z|^n)$. Within arclength $1/(2en)$
of a maximum of $|P|$ there is a point of angular distance at
least $1/(2en)$ from $1$. Thus $\norm P\lesssim n^s M$.
On an arc $|\arg \xi|\le c/n$ about $1$, using the shortest
angular distance and sufficiently small $c=c(s)>0$, we have
$|V(\xi)|\le M/2$. This proves $d_j\gtrsim1/n$. On the same arc
$|\zeta_j-\xi|\lesssim d_j$ and $u\ge\log2$, giving the last
estimate of \eqref{eq:separate} by \eqref{eq:fatou}.

For $|w-\alpha|\le1/n$ we claim
\begin{equation}\label{eq:localP}
 |P^*(w)|\lesssim M|1-\alpha|^{-s}.
\end{equation}
If $|1-\alpha|\le2/n$, use the unweighted bound just proved
and polynomial growth up to $1+1/n$. Otherwise $|1-w|\ge
|1-\alpha|/2$. For $|w|\le1$ use $|V(w)|\le M$, and for
$|w|>1$ use
$|1-w|^s|P^*(w)|=|w|^{n+s}|U(1/\bar w)|$.
On the other hand \eqref{eq:rootV} bounds $|P^*(\alpha)|$
below by $2^{-s}M|1-\alpha|^{-s}$. Cauchy's estimate in the
concentric disk of radius $1/(2n)$ shows that any zero of $P^*$
is at distance at least $c_s/n$ from $\alpha$. Applying this to
$1/\bar\alpha$ gives $1-|\alpha|\gtrsim1/n$ for $|\alpha|\ge1/2$.
The other case is immediate.
\end{proof}

\begin{proposition}\label{prop:size}
Uniformly on $\T$,
\begin{equation}\label{eq:sizes}
    L\asymp n^{-1},\qquad a\asymp n^{-2},\qquad
    \Phi\asymp n.
\end{equation}
In particular the normalized zero measures converge weakly to $\mu$.
\end{proposition}
\begin{proof}
By \eqref{eq:masses} and \eqref{eq:separate}, $ma\gtrsim1/n$.
Taking the derivative at zero in \eqref{eq:poisson} gives
\begin{equation}\label{eq:first}
 ma=-V'(0)=2\int_\T\bar\eta u(\eta)\dd\mu(\eta)\le 2L.
\end{equation}
This is real by symmetry. Put $p_k=\sum_\alpha\alpha^k$. Since
$P^*(z)=\prod_\alpha(1-\bar\alpha z)$, expansion of the logarithm
in \eqref{eq:poisson} gives $|s+p_k|\le 2kL$ for every $k\ge1$.
Consequently $|p_k|^2\ge s^2-4skL$. Take
$N=\lfloor n/(8s)\rfloor$ for $n$ sufficiently large. Equality in
\eqref{eq:power} and the unweighted bound $\norm P\lesssim n^sM$
give
\begin{align*}
 (n+1)L
 &\le s\log(2|P(1)|)-s^2\sum_{k=1}^{N}\frac1k+4sNL\\
 &\le sL+s^2\log n-s^2\log N+O_s(1)+\tfrac12 nL .
\end{align*}
This yields $L\lesssim1/n$ and proves the first two estimates
of \eqref{eq:sizes}.

Choose a fixed large $A=A(s)$ and let $\rho=1-A/n$ for large $n$.
Define $\Phi_\rho=1+\sum_\alpha\mathcal P_{\rho\alpha}$.
By logarithmic differentiation of $V$,
\[
 \Phi_\rho(\xi)=m+1-s\mathcal P_\rho(\xi)
               +2\rho\,\partial_\rho u(\rho\xi).
\]
The last two terms in absolute value are bounded by $2sn/A$
and $4L n^2/A^2$, respectively, the latter by \eqref{eq:poisson}.
Hence $\Phi_\rho\asymp n$. Each kernel $\mathcal P_{\rho\alpha}$
is comparable to $\mathcal P_\alpha$ uniformly on the circle,
since $1-\rho=A/n\lesssim 1-|\alpha|$. This proves
$\Phi\asymp n$ and shows that the angular gaps between consecutive
contacts are comparable to $1/n$ by \eqref{eq:Phi}.

Finally $\sum_\alpha(1-|\alpha|)\le-\log a=2\log n+O_s(1)$,
so every weak limit of the normalized counting measures is carried
by $\T$. The bound $|s+p_k|\le 2kL$ shows that every nonconstant
circular moment of a limit vanishes. Trigonometric approximation identifies the limit
as $\mu$.
\end{proof}

\section{A uniform estimate for the reversed polynomial}\label{sec:reverse}
We need a relative approximation for $V'$ down to a distance of
order $1/n$ from the boundary. The main point is to compare the
boundary density $u$ with the discrete measure of \eqref{eq:H}
on the scale of a single contact interval.

\begin{proposition}\label{prop:reverse}
For $z\in\D$ put $D=n(1-|z|)$. For a sufficiently large fixed
$D_s$, uniformly for $D\ge D_s$,
\begin{equation}\label{eq:vlocal}
  -\frac{(1-z)^2V'(z)}{V(z)}
       =ma\bigl(1+O_s(D^{-1})\bigr),\qquad
  V(z)=1+O_s(D^{-1}).
\end{equation}
Moreover,
\begin{equation}\label{eq:vglobal}
 \sup_{z\in\D}|(1-z)^2 V'(z)|\lesssim n^{-1},\qquad
 ma=2L+O_s(n^{-2}).
\end{equation}
\end{proposition}
\begin{proof}
Partition $\T$ into arcs $I_j$ by assigning points to the nearest
contact, with either convention at a tie. Their lengths are
$O_s(1/n)$ by Proposition~\ref{prop:size}, hence
\begin{equation}\label{eq:cell}
 \int_{I_j} u\dd\mu\lesssim\frac{v_j}{n^2},\qquad
 |1-\eta|\lesssim d_j\quad(\eta\in I_j)
\end{equation}
by \eqref{eq:fatou} and \eqref{eq:separate}. Since
$\sigma_j\asymp1/n$, it follows from \eqref{eq:masses} that
\[
 \int_\T |1-\eta|^2 u(\eta)\dd\mu(\eta)
 \lesssim n^{-2}\sum_j d_j^2v_j\lesssim n^{-2}.
\]
The last assertion of \eqref{eq:vglobal} follows by
\eqref{eq:first} and symmetry.

For $D\ge1$ and $\eta\in I_j$ we also have
$|\zeta_j-z|\lesssim|\eta-z|$. Thus \eqref{eq:cell} gives
\begin{equation}\label{eq:J}
 J(z):=\int_\T\frac{|1-\eta|^2}{|\eta-z|^2}u(\eta)\dd\mu(\eta)
 \lesssim\sum_j\frac{d_j^2v_j}{n^2|\zeta_j-z|^2}
 \lesssim \frac{\Real H(z)}{D}.
\end{equation}
The last step uses the real part in \eqref{eq:H}.
On the other hand, differentiating \eqref{eq:poisson},
\[
 I(z):=-\frac{(1-z)^2 V'(z)}{V(z)}
 = H(z)(1+\B(z))
 =2\int_\T\bar\eta
       \left(\frac{1-z}{1-\bar\eta z}\right)^2u(\eta)\dd\mu(\eta).
\]
Write the fraction as $1+A_\eta$ with
$A_\eta=z(\bar\eta-1)/(1-\bar\eta z)$. The constant term of
the square gives $ma$, and the quadratic term is bounded by $2J$.
For the linear term use $u(\bar\eta)=u(\eta)$. With
$b=\eta+\bar\eta$ we have
\[
 \bar\eta A_\eta+\eta A_{\bar\eta}
   =\frac{z(b-2)(b+1-z)}{(1-\eta z)(1-\bar\eta z)} .
\]
Since $2-b=|1-\eta|^2$, the arithmetic-geometric mean inequality
applied to the two reciprocal squared distances gives
\begin{equation}\label{eq:absorb}
 |I(z)-ma|\lesssim J(z)\lesssim |H(z)|/D .
\end{equation}

We next bound $|\B|$ away from one in $D\ge1$.
Take $r=1-1/n$ and $\xi\in\T$. The individual Blaschke factors
and $1-x\le e^{-x}$ give
\[
 |\B(r\xi)|^2\le
 \exp\left\{-(1-r^2)\left(1+\sum_\alpha
        \frac{1-|\alpha|^2}{|1-\bar\alpha r\xi|^2}\right)\right\}.
\]
The denominators are at most a constant times $|\xi-\alpha|^2$
by \eqref{eq:separate}. Thus $\Phi\gtrsim n$ and the maximum
principle give $|\B(z)|\le q_s<1$ in $D\ge1$. Since
$|I|\ge(1-q_s)|H|$, \eqref{eq:absorb} gives
$(1-q_s-C/D)|H|\le ma$. Choosing $D_s$ sufficiently large yields
$|H|\lesssim ma$ for $D\ge D_s$.
Substituting back proves the first estimate of \eqref{eq:vlocal}.
The second follows from \eqref{eq:poisson}, which gives
$|\log V(z)|\le L+2L/(1-|z|)\lesssim D^{-1}$.

For the remaining layer we use a weighted reversal estimate. For
a polynomial $Q$ of degree at most $n$, $\nu>0$, $0<R<1$,
\begin{equation}\label{eq:revers}
 \norm{(1-z)^\nu Q(z)}
 \le R^{-n-\nu}\max_{|z|=R}|(1-z)^\nu Q(z)|.
\end{equation}
Indeed apply the maximum principle to
$(1-Rw)^\nu w^n\conj{Q(R/\bar w)}$ in the unit disk and take
$w=R\xi$, using $|1-R^2\xi|^2=(1-R^2)^2+R^2|1-\xi|^2$.
Now $(1-z)^2 V'=(1-z)^{s+1}\{(1-z)(P^*)'-sP^*\}$.
Take $R=1-D_s/n$ for large $n$. The factor $R^{-n-s-1}$ is bounded.
The interior estimate, \eqref{eq:revers} and the maximum principle
give the global bound. Enlarging constants covers the finitely
many small $n$.
\end{proof}

Two consequences will be used below. For $\xi\ne1$ and
$y=n|1-\xi|$, integration of \eqref{eq:vglobal} along a radius
gives
\begin{equation}\label{eq:edgeV}
 |V(\xi)-1|\lesssim y^{-1},
\end{equation}
since $\int_0^1|1-t\xi|^{-2}\dd t\lesssim |1-\xi|^{-1}$.
If $y$ is sufficiently large, integrate along an arc of length
$O_s(1/n)$ to the nearest contact. On this arc $|V|\ge1/2$
by \eqref{eq:edgeV} and $|1-z|\asymp|1-\xi|$. It follows that
\begin{equation}\label{eq:edgeu}
 0\le u(\xi)\lesssim y^{-2}\qquad (y\ge Y_s).
\end{equation}

\section{Individual zeros}\label{sec:individual}

\subsection{A radial formula}
For $0<r\le R\le1$ and $|\xi|=1$, integrating
$V'=zU'-mU$ along a radius gives
\begin{equation}\label{eq:int}
 U(r\xi)=(r/R)^mU(R\xi)
       -\int_r^R (r/t)^m V'(t\xi)\frac{dt}{t}.
\end{equation}
At $R=1$ this is an improper integral when $\xi=1$, convergent
since $s>0$. The kernel $m(r/t)^m dt/t$ on $[r,\infty)$ has
mass one and first moment $r/(m-1)$ about $r$.

\begin{lemma}\label{lem:radial}
For $R_*=1-1/n$, $D=n(1-r)\ge 2D_s$ and $n$ large, uniformly in
$\xi\in\T$,
\begin{equation}\label{eq:radial}
 U(r\xi)=(r/R_*)^m U(R_*\xi)+
       \frac{a}{(1-r\xi)^2}\bigl(1+O_s(D^{-1})\bigr).
\end{equation}
For $y=n|1-\xi|>0$ and all $0<r<1$,
\begin{equation}\label{eq:bdy}
 |U(r\xi)-r^m U(\xi)|\lesssim y^{-2}.
\end{equation}
\end{lemma}
\begin{proof}
For $r\le t\le r_1=(1+r)/2$, Proposition~\ref{prop:reverse}
gives $-V'(t\xi)=ma(1+O_s(D^{-1}))/(1-t\xi)^2$.
On this interval
\[
 \left|\frac{(1-r\xi)^2}{(1-t\xi)^2}-1\right|
       \lesssim \frac{t-r}{1-r}.
\]
Integration against the kernel therefore gives a relative error
$O_s(D^{-1})$. The mass above $r_1$ is $(r/r_1)^m\le e^{-D/2}$.
On $[r_1,R_*]$ use \eqref{eq:vglobal}, $ma\asymp1/n$ and
\[
 \frac{|1-r\xi|}{|1-t\xi|}\le
 1+\frac{t-r}{1-t}=\frac{1-r}{1-t}\le D.
\]
The relative contribution is $O_s(D^2 e^{-D/2})$, which proves
\eqref{eq:radial}. For \eqref{eq:bdy} use \eqref{eq:int} with
$R=1$, \eqref{eq:vglobal} and $|1-t\xi|\ge |1-\xi|/2$.
\end{proof}

At a zero $\alpha=r\xi$ with $D$ sufficiently large,
\eqref{eq:radial} implies
\[
 \frac{1}{n^2|1-\alpha|^2}
 \lesssim (r/R_*)^m\lesssim e^{-D}.
\]
Hence $D\le 2\log(D+y)+O_s(1)$. If $D\ge y$ this bounds $D$
by a constant, and if $D<y$ it gives $D\le 2\log y+O_s(1)$.
In particular $D=O_s(\log n)$ uniformly, so
\begin{equation}\label{eq:log}
 -m\log r=D+O_s((D+D^2)/n).
\end{equation}
For large $y$, \eqref{eq:edgeV} gives $|U(\xi)|\ge1/2$ and
\eqref{eq:bdy} gives $r^m\lesssim y^{-2}$. This proves the
opposite estimate in \eqref{eq:uniform}. The lower bound
$D\gtrsim1$ is part of \eqref{eq:separate}.

\subsection{The angular grid}
Use the branch $0<\arg z<2\pi$ for $z^m$ below. For sufficiently
large $D$ and $y$, equations \eqref{eq:radial}, \eqref{eq:bdy}
with $r=R_*$, \eqref{eq:boundary} and \eqref{eq:edgeV} give
\begin{equation}\label{eq:twoterm}
 U(z)=e^{-i\pi s}z^m(1+O_s(y^{-1}))+
       \frac{a}{(1-z)^2}(1+O_s(D^{-1})),\qquad z=r\xi .
\end{equation}
At a zero with large $y$ we have $D=2\log y+O_s(1)$. Replacing
$(1-z)^2$ by $(1-\xi)^2=-\xi|1-\xi|^2$ introduces a relative
error $O_s(D/y)$. We conclude that
\begin{equation}\label{eq:atroot}
 \frac{r^m|1-\xi|^2}{a} e^{i((m+1)t-\pi s)}
          =1+O_s(1/\log y).
\end{equation}
Taking the argument gives \eqref{eq:phase}. Taking the logarithm
of the modulus gives
\begin{equation}\label{eq:radius-a}
 D=\log(|1-\xi|^2/a)+O_s(1/\log y)
\end{equation}
by \eqref{eq:log}, since $y\le2n$. This form involves only the
constant coefficient of the finite extremal polynomial.

\begin{proposition}\label{prop:grid}
For $j\in\Z$ with $t_j=(2\pi j+\pi s)/(m+1)\in(0,2\pi)$, set
\[
 \xi_j=e^{it_j},\qquad y_j=n|1-\xi_j|,\qquad
 z_j=\xi_j\exp\left(\frac1m\log\frac{a}{|1-\xi_j|^2}\right).
\]
There is a fixed $Y_s>1$ such that for every $y_j\ge Y_s$
the region $\{z_j e^{v/m}:v\in\C,\ |v|<1\}$ contains exactly one
zero $\alpha_j$. The regions are disjoint, and
\[
          |\alpha_j-z_j|\lesssim \frac1{n\log y_j}.
\]
Every zero with $y\ge 2Y_s$ occurs in one of these regions.
\end{proposition}
\begin{proof}
For $z=z_j e^{v/m}$, $|v|\le1$, we have $y=y_j+O(1)$ and
$D=2\log y_j+O_s(1)$ by \eqref{eq:sizes} and a Taylor expansion
of the exponential, uniformly since $y_j\le2n$.
For $Y_s$ sufficiently large the region lies inside the disk
and avoids the branch cut. Equation \eqref{eq:twoterm} gives
\begin{equation}\label{eq:rouche}
 \frac{\xi_j|1-\xi_j|^2}{a}\,U(z_j e^{v/m})
            =e^v-1+O_s(1/\log y_j).
\end{equation}
Here $e^{i(mt_j-\pi s)}=\bar\xi_j$ and
$(1-z)/(1-\xi_j)=1+O_s((\log y_j)/y_j)$.
On $|v|=1$ the modulus of $e^v-1$ is bounded below. Rouch\'e's
theorem gives one zero, and $|e^v-1|\gtrsim|v|$ for $|v|\le1$
gives the error estimate. The angular half-width is $1/m$ and
successive centers are spaced by $2\pi/(m+1)$. The cutoff at
both ends of $(0,2\pi)$ keeps the regions apart across the cut.

Conversely, \eqref{eq:phase} assigns to any zero with $y\ge2Y_s$
a grid angle with $|t-t_j|\lesssim 1/(n\log y)$ and $y_j\ge Y_s$.
Since $|y-y_j|\le n|t-t_j|$, we have
$|\log(y/y_j)|\lesssim1/(y\log y)$. Equation \eqref{eq:atroot}
then gives $m|\log(r/|z_j|)|\lesssim1/\log y$. Enlarging $Y_s$ makes the
resulting $|v|$ less than one.
\end{proof}

Only $O_s(1)$ grid angles are discarded, and the unrestricted
grid contains $n+O_s(1)$ angles. Thus at most $O_s(1)$ zeros
remain unassigned. On any arc only a bounded number of assigned
directions can cross either endpoint under the displacement from
the grid. This proves \eqref{eq:disc}. The first retained angle
has $y_j=O_s(1)$, so \eqref{eq:uniform} gives
\eqref{eq:shallow}. In fact $\min_\alpha |1-\alpha|\asymp_s1/n$.

The grid point nearest to $\pi$ gives a zero with
$D=\log(4/a)+O_s(1/\log n)$ by \eqref{eq:radius-a}. At a deepest
zero, \eqref{eq:uniform} now forces $y\gtrsim n$. Using
\eqref{eq:radius-a} again, with $|1-\xi|\le2$, yields
\begin{equation}\label{eq:max-a}
 \max_{\alpha}D=\log(4/a)+O_s(1/\log n),\qquad
 |t-\pi|\lesssim(\log n)^{-1/2}\quad\text{at each maximum}.
\end{equation}
Substitution of Theorem~\ref{th:norm}, proved next, in
\eqref{eq:radius-a} and \eqref{eq:max-a} gives
\eqref{eq:sharpD} and \eqref{eq:deep}, completing
Theorem~\ref{th:zeros}.

\section{The normalizing constant}\label{sec:constant}
This section proves Theorem~\ref{th:norm}. The real-line problem
arises by magnifying a neighborhood of $1$ by the factor $n$.
We include both approximation directions because the location
formula uses the constant at an explicit error scale.

For a bounded continuous function $h$ on $\R$ we use the Fourier
transform with kernel $e^{-ix\lambda}$, interpreted in the sense
of tempered distributions. We say that $h$ has bandwidth at most
$b$ if $\supp\widehat h\subset[-b,b]$. Define
\begin{align}
 \hC_s&=\{h\in C_b(\R): h\ge0,\ |x|^{2s}h(x)\le1,\
                        \supp\widehat h\subset[-1,1]\},\nonumber\\
 \mathcal I_s(h)&=\frac1{4\pi}\int_{\R}
                  -\log\bigl(|x|^{2s}h(x)\bigr)\dd x,\qquad
 C_s=\inf_{h\in\hC_s}\mathcal I_s(h).
 \label{eq:var}
\end{align}
We use $\mathcal I_s$ also for functions satisfying just the two
pointwise constraints, and allow $+\infty$ in the integrand.
We will see that $0<C_s<\infty$
and that the infimum is attained by a unique even function.

\subsection{The finite problem and compactness}
With $w(t)=|1-e^{it}|^{2s}$, the exact variational formula is
\begin{equation}\label{eq:finite}
 L=\frac1{4\pi}\min_T\int_{-\pi}^{\pi}-\log(w(t)T(t))\dd t,
\end{equation}
where $T\ge0$ is a real trigonometric polynomial of degree at
most $n$ satisfying $wT\le1$. Indeed any nonzero such $T$ factors
as $|q(e^{it})|^2$ with $\deg q\le n$, $q(0)>0$, and $q$ zero-free
in $\D$, by Fej\'er--Riesz factorization. Equivalently one can
pair reciprocal zeros of the Laurent polynomial, taking the
exterior zeros and half the multiplicities on $\T$.
The mean of $\log|q|$ is $\log q(0)$ and the mean of $\log w$
is zero. Reversing $q/q(0)$ with respect to degree $n$ gives
a monic competitor of norm at most $1/q(0)$. Equality in
\eqref{eq:finite} is attained by
\[
 T_n(t)=M^{-2}|P^*(e^{it})|^2.
\]
In particular the integrand for $T_n$ is $2u(e^{it})$.

Put $h_n(x)=n^{-2s}T_n(x/n)$. These functions have bandwidth at most
one and are uniformly bounded by the unweighted estimate in
Lemma~\ref{lem:budget}. They are equicontinuous. For instance,
$h_n=h_n*K_0$ for a Schwartz function $K_0$ whose Fourier transform
equals one on a neighborhood of $[-1,1]$, so their derivatives are
bounded by $\sup_n\norm{h_n}_\infty\norm{K_0'}_1$. A locally uniform
subsequential limit $h$ has Fourier support contained in $[-1,1]$
by distributional convergence, and
\[
  |2n\sin(x/(2n))|^{2s} h_n(x)\le1
\]
implies $h\in\hC_s$. Along a subsequence realizing the lower limit,
Fatou's lemma in \eqref{eq:finite} after $x=nt$ gives
\begin{equation}\label{eq:lower}
 C_s\le\mathcal I_s(h)\le\liminf_{n\to\infty}n\log M_{n,s}<\infty .
\end{equation}

\subsection{From the line to the circle}
Fix $0<\eps<1$ and put $N=n-n^\eps$. Choose a nonnegative
$\chi\in C_c^\infty((-2\pi,2\pi))$ with
$\sum_{k\in\Z}\chi(t+2\pi k)=1$, by normalizing a smooth bump
positive on $[-\pi,\pi]$ by its periodization. Put
\[
 \phi(t)=\chi(t)\left(\frac{t}{2\sin(t/2)}\right)^{2s}
\]
on its support, extending smoothly at zero and by zero outside
$(-2\pi,2\pi)$. For $h\in\hC_s$ of finite cost set
\[
 T(t)=N^{2s}\sum_{k\in\Z}\phi(t+2\pi k)h(N(t+2\pi k)).
\]
Then $wT$ is a convex combination of $|x|^{2s}h(x)$ at the
translated arguments $x=N(t+2\pi k)$. It is at most one. By
convexity of $-\log$, and $0\le\chi\le1$,
\begin{equation}\label{eq:convex}
 \frac1{4\pi}\int_{-\pi}^{\pi}-\log(wT)\dd t
       \le \frac{\mathcal I_s(h)}{N}.
\end{equation}

The Fourier series of $T$ truncated to degree $n$ has uniform
error $O_{h,s,\eps,B}(n^{-B})$ for every $B>0$.
To verify this, its coefficient at $k$ is
\[
 \widehat T_k=\frac{N^{2s}}{4\pi^2}
        \big\langle\widehat h,\widehat\phi(k-N\,\cdot\,)\big\rangle.
\]
For any smooth compactly supported $\psi$,
$|\langle\widehat h,\psi\rangle|
 \lesssim \norm h_\infty(\norm\psi_1+\norm{\psi''}_1)$
by integration by parts twice in the Fourier integral.
In the pairing for $\widehat T_k$, insert a smooth cutoff equal
to one near $[-1,1]$ and supported on
$|\lambda|\le 1+n^\eps/(2N)$, with derivatives of orders $j=0,1,2$
bounded by $O(n^j)$. For $|k|>n$, Schwartz decay gives for any $A>0$
\[
 |\widehat T_k|\lesssim_{s,h,A}
 n^{2s+2}(1+|k|-n+n^\eps/2)^{-A}.
\]
Summing gives $O(n^{2s+2+\eps(1-A)})$, so we can achieve
an error $O(n^{-B-1})$ by taking $A>1+(2s+3+B)/\eps$.

If $T_{\le n}$ is the real truncation and $\eta$ its uniform error,
then $(T_{\le n}+\eta)/(1+2^{2s+1}\eta)$ is admissible in
\eqref{eq:finite} and the numerator dominates $T$. Thus
\begin{equation}\label{eq:upcost}
 nL\le(n/N)\mathcal I_s(h)+O_{s,h,\eps,B}(n^{-B}).
\end{equation}
Taking limits in \eqref{eq:lower} and \eqref{eq:upcost} proves
$nL\to C_s$, which is strictly positive by \eqref{eq:sizes}.
Any subsequential limit above attains $C_s$. Strict convexity
of $-\log$ gives uniqueness, since two distinct continuous functions
differ on an interval. Hence the limit $h_s$ is even by reflection
and $h_n\to h_s$ locally uniformly. Equation \eqref{eq:edgeu}
and the rescaling imply the useful pointwise bound
\begin{equation}\label{eq:tail}
 0\le -\log(|x|^{2s}h_s(x))\lesssim |x|^{-2}
       \qquad(|x|\text{ sufficiently large}).
\end{equation}
Indeed, for each such fixed $x$, $n|1-e^{ix/n}|\to|x|$ and
the left side is the limit of $2u(e^{ix/n})$.
Putting $h=h_s$ in \eqref{eq:upcost} gives
$nL\le C_s+O_{s,\eps}(n^{-1+\eps})$.

\subsection{From the circle to the line with a controlled error}
A direct periodic extension would have infinite logarithmic cost.
Instead we interpolate between $h_n$ and $h_s$ away from zero,
then correct the Fourier truncation while keeping both constraints.

Choose $0\le\psi\le1$ smooth, supported in $(-\pi,\pi)$ and
equal to one on $[-1,1]$. Write
$\psi_1(t)=\psi(t)(2\sin(t/2)/t)^{2s}$ on this interval of support,
with the natural smooth extensions, and put
\[
 g(x)=\psi_1(x/n)h_n(x)+(1-\psi(x/n))h_s(x).
\]
Then $0\le |x|^{2s}g(x)\le1$. Its two components after weighting
give a convex combination of $w(x/n)T_n(x/n)$ and
$|x|^{2s}h_s(x)$. By \eqref{eq:finite}, \eqref{eq:tail} and
convexity,
\begin{equation}\label{eq:cost-g}
 \mathcal I_s(g)\le n L+O_s(1/n).
\end{equation}

Fix an even real $\rho\in C_c^\infty((-1,1))$ equal to one on
$[-1/2,1/2]$. For $f=\psi_1,\psi$ set
$\widehat{\widetilde f}(\lambda)=\rho(\lambda/n^\eps)\widehat f(\lambda)$.
In $g$ replace $f(x/n)$ by $\widetilde f(x/n)$ and denote the
result by $\widetilde g$. For each fixed integer $q>s+1$ and any $B>0$,
\begin{equation}\label{eq:cut}
 |\widetilde g(x)-g(x)|\le C n^{-B}(1+|x|/n)^{-2q}.
\end{equation}
Indeed, for either multiplier the omitted transform and its first
$2q$ derivatives have $L^1$ norms $O(n^{-B})$ by Schwartz decay.
Fourier inversion and integration by parts give \eqref{eq:cut}
since $h_n,h_s$ are bounded uniformly. The bandwidth of
$\widetilde g$ is at most $1+n^{-1+\eps}$, by the support rule for
products of functions with compact Fourier support.

For $\ell\ge1$ integral, define
\[
 b_\ell(t)=\left(\frac{\sin t}{t}\right)^{2\ell}
 +\left(\frac{\sin(t-\pi/2)}{t-\pi/2}\right)^{2\ell}.
\]
With removable singularities filled in, this has bandwidth
$2\ell$ and is comparable to $(1+|t|)^{-2\ell}$, since sine and
cosine have no common zero. Choose $B>2s+3$. By \eqref{eq:cut},
with sufficiently large fixed constants $C_1',C_2'$,
\[
 g_+(x)=\widetilde g(x)+C_1'n^{-B}b_q(x/n),\qquad
 e(x)=C_2'n^{2s-B}b_1(x/n)
\]
satisfy $g_+\ge g$ and, for large $n$,
\[
 0\le |x|^{2s}(g_+-g)
   \le C n^{2s-B}(1+|x|/n)^{-2(q-s)}\le e(x)\le1/2 .
\]
Here we used $q>s+1$. The function $g_0=(1-e)g_+$ is nonnegative and
$|x|^{2s}g_0\le(1-e)(1+e)\le1$. Moreover
\[
 \mathcal I_s(g_0)\le\mathcal I_s(g)+O\left(\int_\R e(x)\dd x\right)
       \le nL+O_{s,\eps}(n^{-1}),
\]
since $-\log(1-e)\le2e$ and $\int e=O(n^{2s+1-B})$.
Its bandwidth is at most
$\gamma=1+n^{-1+\eps}+(2q+2)/n$. Thus
$\gamma^{-2s}g_0(x/\gamma)\in\hC_s$. Its cost is exactly
$\gamma\mathcal I_s(g_0)$ by substitution, and
\[
 C_s\le\gamma\mathcal I_s(g_0)
       \le nL+O_{s,\eps}(n^{-1+\eps}).
\]
Combining the two inequalities for $nL$ and using
$ma=2L+O_s(n^{-2})$ from \eqref{eq:vglobal} proves
Theorem~\ref{th:norm}.

\begin{remark}
For $s=1$, the classical formula in \cite{LSV,BR}, in the indexing
of \eqref{eq:def}, gives
$M_{n,1}=\cos(\pi/(2(n+2)))^{-(n+2)}$.
Consequently $C_1=\pi^2/8$ and the additive constant in
\eqref{eq:deep} is $\log(16/\pi^2)$.
\end{remark}

\section{Stability of the limiting zero measure}\label{sec:stability}

Bergman and Rubin \cite[discussion following Conjecture~1]{BR}
point out that asymptotic minimality may allow a different zero
distribution. Every positive coefficient of a relative error of
order $1/n$ permits this phenomenon. The constant $C_s$ determines
how much Poisson mass can then be carried by zeros away from the
$1/n$ neighborhood of the singularity. For $\alpha\in\D$ write
$\mathcal P_\alpha(1)=(1-|\alpha|^2)/|1-\alpha|^2$ as before.

\begin{theorem}\label{th:stability}
Fix $s>0$ and $0\le\Lambda<\infty$. Let $Q_n$ be monic of degree $n$, $M(Q_n)=\norm{(1-z)^s Q_n}$, and
suppose that
\[
 \limsup_{n\to\infty} n\log\frac{M(Q_n)}{M_{n,s}}\le\Lambda<\infty .
\]
For any submultiset $A_n$ of its zeros in $\D$ such that
$\min_{\alpha\in A_n} n|1-\alpha|\to\infty$
(with empty minimum $+\infty$), we have
\begin{equation}\label{eq:stability}
 \limsup_{n\to\infty}\frac1n\sum_{\alpha\in A_n}\mathcal P_\alpha(1)
              \le\frac{\Lambda}{C_s+\Lambda}.
\end{equation}
This bound is attained for each $\Lambda\ge0$. In particular,
$M(Q_n)/M_{n,s}=1+o(1/n)$ forces weak convergence of the normalized
zero measures to $\mu$. A relative error of order $1/n$ does not
suffice in general.
\end{theorem}
\begin{proof}
Each summand after division by $n$ is at most
$2/(n|1-\alpha|)=o(1)$ uniformly in $A_n$. If the conclusion fails,
choose a number $b<1$ strictly between the claimed bound and
the upper limit. Along a subsequence with normalized sums above $b$,
shrink $A_n$ by stopping at the first partial sum reaching $b$. Then
\[
 b_n=\frac1n\sum_{\alpha\in A_n}\mathcal P_\alpha(1)\longrightarrow b,
 \qquad \frac{\Lambda}{C_s+\Lambda}<b<1.
\]
Define
\[
 f_n(x)=\frac{Q_n(e^{ix/n})}{n^sM(Q_n)},\qquad
 B_n(z)=\prod_{\alpha\in A_n}\frac{z-\alpha}{1-\bar\alpha z}.
\]
Both $f_n(x)$ and $B_n(1)f_n(x)/B_n(e^{ix/n})$ have Fourier support
in $[0,1]$, since division by $B_n$ replaces the selected linear
factors by their reversals. They have equal modulus for real $x$
and are bounded uniformly by the unweighted estimate in the proof
of Lemma~\ref{lem:budget}, which applies to every polynomial of
degree at most $n$.

On bounded real intervals,
\[
 \frac{B_n(e^{ix/n})}{B_n(1)}=\exp(ib_n x+o(1)).
\]
Indeed the derivative of the argument of a single factor at angle $t$
is $\mathcal P_\alpha(e^{it})$. For $|t|\le K/n$ the ratio of this
kernel to $\mathcal P_\alpha(1)$ is $1+o(1)$ uniformly in $A_n$,
since $|e^{it}-1|/|1-\alpha|=o(1)$. Integrate and use boundedness
of $b_n$.

By the compactness argument of Section~\ref{sec:constant} take a
further subsequence with $f_n\to f$ locally uniformly on $\R$.
The divided sequence converges locally uniformly to $e^{-ibx}f(x)$.
The common real-line bound gives convergence in tempered
distributions for both sequences. Both limits thus have Fourier
support in $[0,1]$, whence $\supp\widehat f\subset[b,1]$.
By convolution of compactly supported distributions, the Fourier
support of $h=|f|^2$ is contained in $[b,1]-[b,1]$. Its bandwidth
is at most $1-b$, and $|x|^{2s}h(x)\le1$.
The mean of $\log|Q_n|$ on the circle is
$\sum_{|\alpha|>1}\log|\alpha|\ge0$. More precisely, with
$v_n(x)=|2n\sin(x/(2n))|^{2s}|f_n(x)|^2\le1$,
\[
 \frac1{4\pi}\int_{-\pi n}^{\pi n}-\log v_n(x)\dd x
   = n\left(\log M(Q_n)-\sum_{|\alpha|>1}\log|\alpha|\right).
\]
Extend the nonnegative integrand by zero outside $[-\pi n,\pi n]$.
Fatou's lemma as in \eqref{eq:lower} gives
\[
 \mathcal I_s(h)\le\liminf n\log M(Q_n)\le C_s+\Lambda.
\]
With $d=1-b$, the function $d^{-2s}h(x/d)$ belongs to $\hC_s$.
It follows that $C_s\le d\mathcal I_s(h)\le(1-b)(C_s+\Lambda)$,
a contradiction.

For sharpness set $k=\lfloor nC_s/(C_s+\Lambda)\rfloor$ and
$Q_n=z^{n-k}P_{k,s}$ for all sufficiently large $n$. Use the
$n-k$ zeros at the origin as $A_n$. The norm is $M_{k,s}$, and
Theorem~\ref{th:norm} gives the asserted limiting excess $\Lambda$.
The normalized sum in \eqref{eq:stability} is $(n-k)/n$.
In fact Theorem~\ref{th:zeros} gives the limiting zero measure
\[
   \frac{\Lambda}{C_s+\Lambda}\delta_0+
             \frac{C_s}{C_s+\Lambda}\mu .
\]

When $\Lambda=0$, apply \eqref{eq:stability} to all zeros of modulus
at most $r$ for fixed $0<r<1$. Each contributes at least
$(1-r)/(1+r)$ before normalization. Also
$\sum_{|\alpha|>1}\log|\alpha|\le\log M(Q_n)=O_s(1/n)$, so reflection
of all exterior roots into the disk moves each by $O_s(1/n)$ and
does not increase the norm. Write $\widetilde Q_n$ for the monic
polynomial after reflection, $p_k$ for the power sums of its roots,
and $L_n=\log M(Q_n)$. The analytic function
\[
 L_n-\log\big((1-z)^s\widetilde Q_n^*(z)\big)
\]
has nonnegative real part in $\D$, with the logarithm chosen to
vanish at zero. On $|z|=u<1$ the $k$th Fourier coefficient of this
real part is $u^k(s+\overline{p_k})/(2k)$ for $k\ge1$. Its modulus
is bounded by the mean $L_n$. Letting $u\uparrow1$ yields
$|s+p_k|\le 2kL_n$ even if some zeros are on $\T$. Reflection
preserves weak limits, all of which are supported on $\T$ by the
interior count. Since $p_k/n\to0$ for every fixed $k\ge1$,
trigonometric approximation identifies each limit with $\mu$.
\end{proof}

The distance condition in Theorem~\ref{th:stability} is essential.
For $Q_n=P_{n,s}$ one has the exact identity
\[
 \sum_{\alpha}\mathcal P_\alpha(1)=\frac{n}{s+1}.
\]
Indeed, by \eqref{eq:contact},
$(P^*)'-zP'+mP=s(P^*-zP)/(1-z)$.
At $1$, writing $A=(P'(1)-(P^*)'(1))/P(1)$ gives
$m-A=s(1+A)$, whereas \eqref{eq:Phi} gives $\Phi(1)=1+A$.
The contribution from outside an expanding multiple of
the $1/n$ scale satisfies
\[
 \lim_{R\to\infty}\limsup_{n\to\infty}
 \frac1n\sum_{n|1-\alpha|\ge R}\mathcal P_\alpha(1)=0.
\]
Otherwise, choosing violating pairs $R_j,n_j\to\infty$ with $n_j$
strictly increasing and using empty submultisets at all remaining
indices would contradict \eqref{eq:stability} with $\Lambda=0$.

\section{Zeros on polynomial lemniscates}\label{sec:lemni}
For an integer $d\ge2$ consider $E_d=\{z\in\C:|z^d-1|=1\}$. Write $T_k$
for the monic polynomial of least norm on $E_d$ of degree $k$.
The polynomial and the extremal norm are unchanged on filling in
the bounded components of the complement, by the maximum principle.

\begin{corollary}\label{cor:lemni}
For each integer $1\le l<d$ the normalized zero measures of
$T_{dn+l}$ converge to the equilibrium measure of $E_d$ as
$n\to\infty$. Moreover
\[
 \min\{|z|:T_{dn+l}(z)=0,\ z\ne0\}\asymp_{d,l} n^{-1/d}.
\]
The remaining degree class satisfies $T_{dn}=(z^d-1)^n$ for every $n$.
\end{corollary}
\begin{proof}
By rotation and uniqueness of the monic extremizer
\cite[Corollary~6]{NSZ}, $T_{dn+l}$ is $z^l$ times a monic
polynomial in $z^d$. Use the coordinate $w=1-z^d$ so that the
weight vanishes at $w=1$. Since $|z|^l=|1-w|^{l/d}$ and the map
is onto $\T$ on $E_d$, we have
\begin{equation}\label{eq:pull}
        T_{dn+l}(z)=(-1)^n z^l P_{n,l/d}(1-z^d).
\end{equation}
This is the reduction of \cite[Section~1]{BR} with the rotation
chosen to match \eqref{eq:def}. For $l=0$ the corresponding
unweighted minimizer is $w^n$.

For a continuous test function, average its values over the $d$
solutions of $z^d=1-w$, counting multiplicities. This average
is continuous in $w$, including at $w=1$. The $l$ zeros at the
origin in \eqref{eq:pull} have total mass $l/(dn+l)\to0$.
It follows from Theorem~\ref{th:zeros} that the limit is the
uniformly weighted pullback of $\mu$. Its logarithmic potential
in the convention with kernel $\log|z-t|$ is
\[
 \frac1d\int_\T \log |z^d-1+w|\dd\mu(w)
       =\frac1d\log^+|z^d-1|.
\]
The potential is constant on $E_d$, so the pullback is its
equilibrium measure by the constant-potential criterion. The
estimate on the nearest nonzero root follows from
$\min_\alpha|1-\alpha|\asymp_s n^{-1}$ in
Section~\ref{sec:individual}.
\end{proof}

For example $P_{1,s}(z)=z+s/(s+2)$ by \eqref{eq:contact} at zero.
Thus for the Bernoulli lemniscate, $T_3(z)=z(z^2-6/5)$.
The even-degree limiting measure gives equal mass to $1$ and
$-1$, whereas the odd-degree limit is supported on the two lobes.
Corollary~\ref{cor:lemni} answers the case $P(z)=z^d-1$, $r=1$
of the more general question in \cite[Problem~5.9]{Rub}.

\section{Three conjectures}\label{sec:future}
We first ask a moderate question about the change of curvature
of the norm. A second question about the order of the zeros is
easy to state, even though it involves a finer scale than the
error in \eqref{eq:sharpD}. Our challenge for AI-assisted
mathematics concerns the interaction between distinct singularities.

For $s>0$ put $N_k=k+s+1$, $x_k=N_k^{-2}$ and
$y_k=N_k\log M_{k,s}$. Consider the difference of the two consecutive
secant slopes
\[
 \Delta_n(s)=\frac{y_n-y_{n+1}}{x_n-x_{n+1}}
             -\frac{y_{n+1}-y_{n+2}}{x_{n+1}-x_{n+2}}.
\]
\begin{conjecture}[A change of convexity]\label{conj:circle-curvature}
For each $n\ge1$ there is a number $\sigma_n>0$ such that
$\operatorname{sgn}\Delta_n(s)=\operatorname{sgn}(s-\sigma_n)$
for every $s>0$. The sequence $(\sigma_n)$ is strictly increasing
and bounded above by $1$.
\end{conjecture}
The difference eliminates every term affine in $N_k^{-2}$ in the
scaled log norm. At $s=1$, $y_k$ is the value at $x_k$ of
$-x^{-1}\log\cos(\pi\sqrt{x}/2)$. Its power series has strictly
positive coefficients, as follows by integrating the series of
$\tan t$ using $(\tan t)'=1+\tan^2 t$. Thus $\Delta_n(1)>0$.
Solving for the alternating extrema of the primitive and refining
the residuals with decimal arithmetic gives sign changes near
$0.373020$, $0.390500$, $0.396339$ and $0.397077$ for
$n=1,4,16,64$, respectively. The data suggest a limit near $0.397$.
They cannot decide whether there is just one sign change.

\begin{conjecture}[Strict radial ordering]\label{conj:circle-order}
For $s>0$ and $n\ge3$, the zeros of $P_{n,s}$ in the closed upper
half-plane admit an ordering with strictly increasing arguments in
$[0,\pi]$ and strictly decreasing moduli.
\end{conjecture}

Near $\pi$ the main terms in \eqref{eq:sharpD} at adjacent grid
angles can differ by only $O_s(n^{-2})$. The error does not
distinguish these roots. Here is a verification for $s=1$.
Put $N=n+2$, $b=\cos(\pi/(2N))$ and $c=\sin(\pi/(2N))$.
The extremal primitive at $z=e^{2it}$ is
$2b^{-N}e^{iNt}\cos(Nu)$, where $\cos u=b\cos t$
\cite{LSV,BR}. Indeed this is a monic polynomial with all zeros
on $\T$, a double zero at $1$ and norm $2M_{n,1}$.

On $(0,1)$ we have $V>0$ and $W=V(1+\B)>0$, so \eqref{eq:H}
gives $V'<0$ and \eqref{eq:int} gives $U>0$.
At a zero of $P_{n,1}$ in the closed upper half-plane write
$t=a+id$, $0<a\le\pi/2$, $d>0$. Choose $0<\Real u\le\pi/2$,
$\Imag u>0$ and write $b\sin t=c\sinh w$ with
$w=x+iy$, $x>0$ and $0\le y<\pi/2$.
Then $\sin u=c\cosh w$ and $u'=\tanh w$. At a critical point
$e^{2iNu}=(u'-1)/(u'+1)=-e^{-2w}$, so $\Imag u=x/N$.
Taking real and imaginary parts gives
\[
 \sin(\Real u)=A\cos y,\quad \cos(\Real u)=B\sin y,\qquad
 A=\frac{c\cosh x}{\cosh(x/N)},\quad B=\frac{c\sinh x}{\sinh(x/N)} .
\]
Both $A,B$ increase strictly by logarithmic differentiation,
and $B>A$. Thus
$A^2\cos^2y+B^2\sin^2y=1$ forces $y$ to decrease and $\Real u$
to increase with $x$. Finally
$\tan a=\tan(\Real u)\tanh x$ and
$\tanh d=\tanh(x/N)/\tanh x$ increase strictly, with the first
identity interpreted by continuity at $a=\pi/2$. For the second
use $\sinh(2x)>N\sinh(2x/N)$. Equal $x$ would give identical
zeros. Since $|z|=e^{-2d}$, this proves the ordering for $s=1$.

Two conjugate singularities can leave a zero well inside the disk.
What happens when this zero reaches the layer occupied by the other
zeros?  A particularly simple transition is suggested by two equal
powers near $i$ and $-i$.

\begin{conjecture}[Collision of two free zeros]\label{conj:circle-collision}
Fix $s>0$, write $C=C_s$, let $n\to\infty$ through $n\equiv3\pmod4$, and put $N=n+1+2s$.
Let $d>0$ solve $2Cde^d=N^4$. For $\sigma\in\R$ set
\[
 \theta=\frac{\pi}{2}+\frac{4C}{sN^2}
            -\frac{2C(d^2+2\sigma d)}{sN^4},
 \qquad W(z)=(1-2z\cos\theta+z^2)^s,
\]
with $W(0)=1$. Let $P$ be the monic polynomial of degree $n$
minimizing $\norm{WP}$. Then, locally uniformly in $w\in\C$ and
uniformly for $\sigma$ in compact real intervals,
\[
 \frac{N^4}{2Cd}\,(WP)\bigl(e^{-(d+w)/N}\bigr)
             \longrightarrow e^{-w}+w-\sigma .
\]
\end{conjecture}

At $\theta=\pi/2$ the substitution $z\mapsto-z^2$ leaves an exact
free zero at the origin, by rotation and uniqueness. The proposed
scale can be seen from a formal matching calculation. Write
$\theta=\pi/2+\tau/N^2$ and $z=e^{-x/N}$. At $\xi=e^{i\theta}$
the phase $\bar\xi^{\,n+1}\overline{(1-\xi^2)^s}/(1-\xi^2)^s$
is $e^{-i\tau/N}$. Combining the two single-site double poles
with a pair of opposite angular residues proportional to this
phase shift suggests the rational function
\[
 D_\rho(e^{it})=4C\,\frac{1-\rho\cos t}{\cos^2 t},
 \qquad \rho=\frac{s\tau}{4C}.
\]
Here $\cos t=(z+z^{-1})/2$. Nonnegativity on $\T$ requires $|\rho|\le1$. At $\rho=1$ a double zero
appears at $z=1$. Retaining the oscillatory term together with
$-D_\rho(z)/(2N^2)$ suggests
\[
 (WP)(e^{-x/N})\ \simeq\
 e^{-x}+\frac{Cx^2}{N^4}-\frac{2C(1-\rho)}{N^2}.
\]
The exponential and the quadratic have opposite slopes of equal
magnitude at $x=d$. Balancing their values there gives the
centering in the conjecture. This is a prediction, since even a
relative error of order $1/d$ in the quadratic can change the
limiting function. The single-site estimate \eqref{eq:radial}
does not control cancellation to this accuracy.

For example, solving the contact equations at $s=1$, $n=191$
gives two zeros in the $w$ coordinate near
$-0.247\pm1.245i$ at $\sigma=0$ and near $-1.174$, $1.885$
at $\sigma=2$. These computations suggest a change in the number
of real zeros but do not locate its limiting threshold.

The proposed limit has a double zero at $w=0$ when $\sigma=1$. For fixed
$\sigma$ just below one the two nearby zeros form a nonreal
conjugate pair, and just above one they are both real. Thus a
positive answer would locate the transition and describe both
zeros through the same local equation. Failure would indicate
that a further interaction survives at the scale of the collision.

\section*{Methods and declarations}
\noindent\textit{Research methods.}
OpenAI Codex was used to search the literature, generate and
revise candidate proofs, look for counterexamples, and draft
the mathematical text. Inputs included the published conjectures
and intermediate derivations. Checks included alternative derivations
and finite numerical examples. Lean~4.24.0 was used for selected
algebraic steps, including the support count in Lemma~\ref{lem:trace},
the product calculation in Proposition~\ref{prop:fiber} and the
conjugate-pair identity in Proposition~\ref{prop:reverse}. The
proofs in this article do not rely on these checks.

\smallskip
\noindent\textit{AI use declaration.}
The use of generative AI in the research and writing is described
above. The author assumes full responsibility for the mathematical
claims, citations and final text.

\smallskip
\noindent\textit{Data availability.}
All arguments supporting the results are contained in the article.
Supporting Lean~4 algebraic checks and Python verification scripts
are provided in the ancillary directory \texttt{anc/}.

\end{document}